\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The unicyclic graphs with the smallest positive and negative square energy}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\splus}{s^{+}}
\newcommand{\sminus}{s^{-}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Smallest square energies of unicyclic graphs]{The unicyclic graphs with the smallest positive and negative square energy}
\author{Dylan Ireland}
\date{January 2027}

\begin{document}

\begin{abstract}
The positive square energy of a graph is the sum of the squares of the positive eigenvalues of its adjacency matrix,
and the negative square energy is the same sum over the negative eigenvalues. A unicyclic graph is a connected graph
with exactly one cycle. Abiad, de Lima, Desai, Guo, Hogben and Madrid computed both energies for all non-bipartite
unicyclic graphs with at most 18 vertices. They asked whether two graphs that they found are the minimizers for every
larger number of vertices: a pentagon with a star attached for the positive square energy, and a triangle with a star
attached for the negative one. In both graphs a leaf of the star is identified with a vertex of the cycle. We prove
that the answer to both questions is yes, and that the minimizers are unique. More precisely, for every odd cycle
length we find the unique graph for which the two square energies differ most among the unicyclic graphs with this
cycle length and a given number of vertices greater than the cycle length. The proof compares matching polynomials
inside an integral formula of Ning and Zeng. The same formula also gives the sign of the difference of the two square
energies for a class of graphs with several odd cycles.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Square energies}
All graphs in this paper are finite and simple. Let $G$ be a graph with $n$ vertices and $m$ edges, and let
$\lambda_1,\dots,\lambda_n$ be the eigenvalues of its adjacency matrix. The \emph{positive square energy} and the
\emph{negative square energy} of $G$ are
\[
\splus(G)=\sum_{\lambda_i>0}\lambda_i^2,\qquad \sminus(G)=\sum_{\lambda_i<0}\lambda_i^2 .
\]
Their sum is the trace of the square of the adjacency matrix, which is $2m$. So everything is known about the pair
once we know the difference
\[
D(G)=\splus(G)-\sminus(G)=\sum_{i=1}^n\lambda_i|\lambda_i| .
\]
For a bipartite graph the spectrum is symmetric about $0$, and $D(G)=0$. In this sense $D(G)$ measures the effect of
odd cycles. For the triangle the eigenvalues are $2,-1,-1$, hence $\splus=4$, $\sminus=2$ and $D=2$.

Elphick, Farber, Goldberg and Wocjan \cite{EFGW} conjectured that $\min(\splus(G),\sminus(G))\ge n-1$ for every connected
graph with $n$ vertices. This was proved recently by Liu, Tang and Zhang \cite{LTZ}, and Hu, Liu and Wang \cite{HLW}
determined the cases of equality. Before that, unicyclic graphs, the connected graphs with exactly one cycle, were
regarded as a particularly difficult case \cite{ADDGHM,AKMPZ}. They have $m=n$, so that
\begin{equation}\label{eq:half}
\splus(G)=n+\tfrac12D(G),\qquad \sminus(G)=n-\tfrac12D(G).
\end{equation}

\subsection{The question}
For odd $k\ge3$ and $n\ge k+1$ let $H(n,k)$ be the following graph with $n$ vertices. Take a cycle $C_k$, join one new
vertex $v$ to one vertex of the cycle, and join the remaining $n-k-1$ vertices to $v$ as leaves. For $n\ge k+2$ this is the
graph called $H_n^k$ in \cite{ADDGHM}, where it is described as the star $K_{1,n-k}$ with one leaf identified with a
vertex of $C_k$. The graph $H(k+1,k)$ is the cycle with one pendant vertex.

Abiad, de Lima, Desai, Guo, Hogben and Madrid computed the two square energies of all non-bipartite unicyclic graphs with
$3$ to $18$ vertices. In this range $H(n,5)$ is the minimizer of $\splus$ for $n\ge7$, and $H(n,3)$ is the minimizer of
$\sminus$ for $n\ge5$. They asked whether this goes on.

\begin{question}[{\cite[Question 4.40]{ADDGHM}}]\label{q}
Let $G$ be a non-bipartite unicyclic graph on $n\ge19$ vertices. Is $\splus(G)\ge\splus(H(n,5))$? Is
$\sminus(G)\ge\sminus(H(n,3))$?
\end{question}

\subsection{Results}
We show that both answers are yes. The main step treats each cycle length separately.

\begin{theorem}\label{thm:length}
Let $k\ge3$ be odd, let $n>k$, and let $G$ be a unicyclic graph with $n$ vertices whose cycle has length $k$. If $G$ is not
isomorphic to $H(n,k)$, then $|D(G)|<|D(H(n,k))|$. Moreover, for $n\ge k+1$ the number $|D(H(n,k))|$ is strictly increasing
in $n$ and smaller than
\[
|D(C_k)|=2\left(\sec\frac{\pi}{k}-1\right).
\]
\end{theorem}

\begin{theorem}\label{thm:min}
Let $G$ be a unicyclic graph with $n$ vertices.
\begin{enumerate}
\item[(a)] If $n\ge4$ and $G$ is not isomorphic to $H(n,3)$, then $\sminus(G)>\sminus(H(n,3))$.
\item[(b)] If $n\ge6$ and $G$ is not isomorphic to $H(n,5)$, then $\splus(G)>\splus(H(n,5))$.
\end{enumerate}
\end{theorem}

Theorem \ref{thm:min} contains the answer to Question \ref{q}, with uniqueness. For at most $18$ vertices it agrees with
the computation in \cite{ADDGHM}. Since $\splus+\sminus=2n$, the graph $H(n,3)$ is also the unique maximizer of $\splus$
and $H(n,5)$ is the unique maximizer of $\sminus$ among unicyclic graphs with these numbers of vertices. The small cases that are missing in (b)
are simple: for $n=5$ the unique minimizer of $\splus$ among the non-bipartite unicyclic graphs is $C_5$, because all others
contain a triangle and have $\splus>n$ (Lemma \ref{lem:uni} below), and for $n=3$ and $n=4$ there is only one non-bipartite unicyclic graph.

Table \ref{tab} shows the first values. They are rounded to six decimal places and agree with the corresponding entries of
\cite[Table 4.2]{ADDGHM}.

\begin{table}[ht]
\centering
\begin{tabular}{lccccccc}
\toprule
$n$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$\\
\midrule
$\sminus(H(n,3))$ & $5.073208$ & $6.060343$ & $7.051905$ & $8.045829$ & $9.041196$ & $10.037521$ & $11.034519$\\
$\splus(H(n,5))$ & $5.854800$ & $6.797054$ & $7.786641$ & $8.781530$ & $9.778404$ & $10.776269$ & $11.774708$\\
\bottomrule
\end{tabular}
\medskip
\caption{The smallest negative and positive square energies of unicyclic graphs with $n$ vertices.}\label{tab}
\end{table}

The third result is a by-product. It concerns the sign of $D$ for some graphs that may have more than one odd cycle. Here a
cycle of $G$ is a subgraph, not necessarily an induced one, and $G-V(C)$ is the graph without the vertices of $C$.

\begin{theorem}\label{thm:sign}
Let $G$ be a graph that contains an odd cycle. Suppose that the lengths of all odd cycles of $G$ are congruent to the same
number $r\in\{1,3\}$ modulo $4$, and that $G-V(C)$ is a forest for every odd cycle $C$ of $G$. Then $\splus(G)>\sminus(G)$
if $r=3$, and $\splus(G)<\sminus(G)$ if $r=1$.
\end{theorem}

Examples with $r=3$ are $K_4$, several triangles that share one edge, and several triangles that share one vertex. An example with
$r=1$ is given by several pentagons that share one vertex. In all of them trees may be attached to the vertices.

\subsection{Earlier work and the idea of the proof}
Akbari, Kumar, Mohar, Pragada and Zhang \cite{AKMPZ} computed $\splus$ and $\sminus$ of the cycles and conjectured the sign
of $D(G)$ for unicyclic graphs: if the cycle has odd length $k$, then $D(G)>0$ for $k\equiv3$ and $D(G)<0$ for
$k\equiv1\pmod4$. Ning and Zeng \cite{NZ} proved this. They express $D(G)$ as an integral of an explicit function of
matching polynomials (Lemmas \ref{lem:int} and \ref{lem:uni} below), and this formula is the starting point of our proof as well.
Akbari, Hu and Liu \cite[Lemma 3.3]{AHL} used the same formula to compare a unicyclic graph with its cycle. For
$k\equiv1\pmod4$ they obtain $n-\splus(G)\le\sec(\pi/k)-1$, and their argument gives $|D(G)|\le|D(C_k)|$ for all odd $k$.
We use this comparison in the proof of Theorem \ref{thm:min}. Zhang \cite{Z} had proved lower bounds for the
square energies of unicyclic graphs, among them $\min(\splus,\sminus)\ge n-2$.

There is also recent work on graphs with more edges. Correia \cite{C} and Okechukwu \cite{O} prove lower bounds for
$\splus$ of connected graphs with at least $n+1$ edges, and their papers also contain the sign of $D$ for unicyclic graphs. Hu \cite{H} gives
the unique minimizer of $\splus$ among all connected graphs with $n$ vertices and at least $n+1$ edges, in a preprint for which
the author asks for verification. One step there compares determinants for every value of the integration variable, which is
close to what we do here. These papers concern another class of graphs and we do not use them.

What is new here is the comparison of unicyclic graphs with each other. The integrand for $D(G)$ depends on $G$ only
through the quotient of two matching polynomials. We write this quotient as a polynomial in $k$ quantities, one for each
vertex of the cycle, which describe the trees that hang there. For trees these quantities obey a simple recursion, and
the recursion shows that among all trees with a given number of vertices one is best for every value of the integration
variable at the same time.

\section{The integral formula}

Throughout the paper $t$ is a positive real number. For a graph $J$ with $h$ vertices let $m_j(J)$ be the number of matchings
of $J$ with exactly $j$ edges, and put
\[
M_J(t)=\sum_{j\ge0}m_j(J)\,t^{h-2j}>0 .
\]
For the graph without vertices this is $1$. If $J$ is the disjoint union of $J_1$ and $J_2$, then $M_J=M_{J_1}M_{J_2}$. This
function is the matching polynomial up to signs; see Godsil's book \cite{G}.

\begin{lemma}[{Ning and Zeng \cite[Lemma 2.4]{NZ}}]\label{lem:int}
For a graph $G$ with eigenvalues $\lambda_1,\dots,\lambda_n$ put $\Theta(t)=\sum_{i=1}^n\arctan(\lambda_i/t)$. Then
\begin{equation}\label{eq:int}
D(G)=-\frac4\pi\int_0^\infty t\,\Theta(t)\,dt .
\end{equation}
\end{lemma}

\begin{proof}
For real $x$ we have $\int_0^\infty x^3/(x^2+t^2)\,dt=\frac\pi2x|x|$, so $D(G)=\frac2\pi\int_0^\infty\sum_i\lambda_i^3/(\lambda_i^2+t^2)\,dt$.
Since $x^3/(x^2+t^2)=x-t^2x/(x^2+t^2)$ and the eigenvalues have sum $0$,
\[
\sum_i\frac{\lambda_i^3}{\lambda_i^2+t^2}=-t^2\sum_i\frac{\lambda_i}{\lambda_i^2+t^2}=t^2\,\Theta'(t) .
\]
Hence $D(G)=\frac2\pi\int_0^\infty t^2\,\Theta'(t)\,dt$. The function $\Theta$ is bounded, and for $t\to\infty$ it is $O(t^{-3})$,
again because the eigenvalues have sum $0$. So $t^2\,\Theta(t)$ tends to $0$ for $t\to0$ and for $t\to\infty$, and integration by
parts gives \eqref{eq:int}.
\end{proof}

The number $\Theta(t)$ is an argument of the product
\[
P(t)=\prod_{j=1}^n(t+i\lambda_j),
\]
because every factor has positive real part and principal argument $\arctan(\lambda_j/t)$. So $\Theta$ is the continuous
choice of $\arg P(t)$ on $(0,\infty)$ that tends to $0$ for $t\to\infty$.

\begin{lemma}\label{lem:sachs}
For every graph $G$,
\begin{equation}\label{eq:sachs}
P(t)=\sum_S(-2)^{c(S)}\,i^{-|V(S)|}\,M_{G-V(S)}(t),
\end{equation}
where $S$ runs over all sets of pairwise vertex-disjoint cycles of $G$, including the empty set, $c(S)$ is the number of cycles
in $S$ and $V(S)$ is the set of their vertices.
\end{lemma}

\begin{proof}
This is the theorem of Sachs \cite{S} on the coefficients of the characteristic polynomial, sorted by the cycles that occur. We recall the short proof. Let $A$
be the adjacency matrix and expand $\det(xI-A)$ as a sum over permutations. In a term that is not zero, the fixed points of the
permutation contribute $x$ each, the cycles of length $2$ are edges of $G$, and the cycles of length $\ell\ge3$ run along
cycles of $G$. A cycle of length $\ell\ge2$ contributes $(-1)^{\ell-1}$ to the sign of the permutation and $(-1)^\ell$ through the entries of $-A$,
together $-1$. Every cycle of $G$ can be run through in two directions. Therefore
\[
\det(xI-A)=\sum_S(-2)^{c(S)}\sum_{j\ge0}(-1)^jm_j(G-V(S))\,x^{n-|V(S)|-2j} .
\]
For $x=it$ the inner sum is $i^{\,n-|V(S)|}M_{G-V(S)}(t)$. Since $P(t)=(-i)^n\det(itI-A)$ and $(-i)^n=i^{-n}$, the claim follows.
\end{proof}

\begin{lemma}[Ning and Zeng \cite{NZ}]\label{lem:uni}
Let $G$ be a unicyclic graph whose cycle $C$ has odd length $k$, and let $F=G-V(C)$. Put $\varepsilon=1$ if $k\equiv3\pmod4$ and
$\varepsilon=-1$ if $k\equiv1\pmod4$. Then
\begin{equation}\label{eq:uni}
D(G)=\varepsilon\,\frac4\pi\int_0^\infty t\arctan\left(\frac{2M_F(t)}{M_G(t)}\right)dt .
\end{equation}
In particular $D(G)>0$ if $k\equiv3\pmod4$, and $D(G)<0$ if $k\equiv1\pmod4$.
\end{lemma}

\begin{proof}
In \eqref{eq:sachs} the set $S$ is empty or consists of $C$, so $P(t)=M_G(t)-2i^{-k}M_F(t)$. Here $i^{-k}=\varepsilon i$, hence
$P(t)=M_G(t)-2\varepsilon i\,M_F(t)$. The real part is positive for all $t>0$. So the continuous argument that tends to $0$ is the
principal one, and $\Theta(t)=-\varepsilon\arctan(2M_F(t)/M_G(t))$. Now use \eqref{eq:int}.
\end{proof}

\section{Proof of Theorem \ref{thm:length}}

\subsection{Rooted trees}
For a tree $T$ with root $x$ put
\[
\rho_{T,x}(t)=\frac{M_T(t)}{M_{T-x}(t)} .
\]
If $y$ is a child of $x$, let $T_y$ be the subtree that consists of $y$ and its descendants, with root $y$.

\begin{lemma}\label{lem:tree}
Let $T$ be a tree with $h$ vertices and root $x$. Then
\begin{equation}\label{eq:rec}
\rho_{T,x}(t)=t+\sum_{y}\frac1{\rho_{T_y,y}(t)},
\end{equation}
where $y$ runs over the children of $x$, and
\begin{equation}\label{eq:tree}
t\le\rho_{T,x}(t)\le t+\frac{h-1}t .
\end{equation}
If $T$ is the star with centre $x$, then the second inequality is an equality for all $t$. For every other rooted tree it is strict for
all $t$.
\end{lemma}

\begin{proof}
The matchings of $T$ that do not cover $x$ are the matchings of $T-x$. Those that contain the edge $xy$ correspond to the matchings
of $T-x-y$. Counting the powers of $t$, we get $M_T=t\,M_{T-x}+\sum_yM_{T-x-y}$. The forest $T-x$ is the disjoint union of the trees
$T_y$, and $T-x-y$ differs from it only in that $T_y$ is replaced by $T_y-y$. Division by $M_{T-x}$ gives \eqref{eq:rec}.

By induction on $h$ every term of the sum in \eqref{eq:rec} is positive and at most $1/t$. Let $c$ be the number of children of $x$. Then $c\le h-1$, and
$t\le\rho_{T,x}(t)\le t+c/t$, which proves \eqref{eq:tree}. If $c<h-1$, the second inequality in \eqref{eq:tree} is strict. If
$c=h-1$, then all vertices other than $x$ are children of $x$ and leaves, so $T$ is the star with centre $x$, every $\rho_{T_y,y}(t)$
is $t$, and equality holds.
\end{proof}

\subsection{The cycle}
Let $G$ be a unicyclic graph with $n$ vertices whose cycle $C$ has the vertices $c_1,\dots,c_k$ in this order, where $k$ is odd. If we
delete the $k$ edges of $C$, we get trees $T_1,\dots,T_k$ with $c_i\in T_i$. We take $c_i$ as the root of $T_i$ and write
\[
\rho_{T_i,c_i}(t)=t+d_i(t) .
\]
By Lemma \ref{lem:tree}, $d_i(t)\ge0$. If $T_i$ has only one vertex, then $d_i=0$.

\begin{lemma}\label{lem:cycle}
Let $F=G-V(C)$, and let $P_{k-1}$ be the path with $k-1$ vertices. Then for all $t>0$
\begin{equation}\label{eq:cycle}
\frac{M_G(t)}{M_F(t)}\ge M_{C_k}(t)+M_{P_{k-1}}(t)\sum_{i=1}^kd_i(t),
\end{equation}
with equality if at most one of the trees $T_i$ has more than one vertex.
\end{lemma}

\begin{proof}
Sort the matchings of $G$ by the set $N$ of cycle edges that they contain, which is a matching of $C_k$. The remaining edges
form a matching of the disjoint union of the trees $T_i$ for which $c_i$ is not covered by $N$ and the forests $T_i-c_i$ for which $c_i$
is covered by $N$. Since $M_F=\prod_iM_{T_i-c_i}$, division by $M_F$ gives
\[
\frac{M_G(t)}{M_F(t)}=\Phi\bigl(t+d_1(t),\dots,t+d_k(t)\bigr),\qquad
\Phi(r_1,\dots,r_k)=\sum_N\ \prod_{c_i\text{ not covered by }N}r_i ,
\]
where $N$ runs over the matchings of $C_k$. The polynomial $\Phi$ has nonnegative coefficients and degree at most $1$ in every variable. At the
point $(t,\dots,t)$ its value is $M_{C_k}(t)$, and its derivative with respect to $r_i$ is the same sum over the matchings of the
path $C_k-c_i$, which is $M_{P_{k-1}}(t)$. Now expand $\Phi$ about $(t,\dots,t)$ in powers of the $d_i$. All terms are nonnegative,
the terms of degree at most $1$ are the right side of \eqref{eq:cycle}, and all other terms contain a product $d_id_j$ with $i\ne j$.
\end{proof}

\subsection{The best tree}
\begin{proof}[Proof of Theorem \ref{thm:length}]
Put
\[
d^*(t)=\frac1{t+(n-k-1)/t} .
\]
Suppose that $T_i$ has more than one vertex, and let $y$ be a child of $c_i$. The subtree $T_y$ has no vertex on the cycle, so it
has at most $n-k$ vertices. By \eqref{eq:rec} and \eqref{eq:tree},
\begin{equation}\label{eq:best}
d_i(t)\ge\frac1{\rho_{T_y,y}(t)}\ge d^*(t) .
\end{equation}
In the graph $H(n,k)$ exactly one of the trees has more than one vertex. Its root has one child, and the subtree of this child is a star with
$n-k$ vertices and the child as centre. So \eqref{eq:best} holds with equality for this tree, and by Lemma \ref{lem:cycle}
\begin{equation}\label{eq:H}
\frac{M_{H(n,k)}}{M_{H(n,k)-V(C)}}=M_{C_k}+M_{P_{k-1}}\,d^* .
\end{equation}

Now let $G$ be as in the theorem and not isomorphic to $H(n,k)$. Since $n>k$, at least one tree $T_i$ has more than one vertex. We claim that
\begin{equation}\label{eq:strict}
\sum_{j=1}^kd_j(t)>d^*(t)\qquad\text{for all }t>0 .
\end{equation}
If two of the trees have more than one vertex, the sum is at least $2d^*(t)$ by \eqref{eq:best}. Otherwise let $T_i$ be the only such tree.
If $c_i$ has two or more children, then by \eqref{eq:rec} the number $d_i(t)$ is a sum of at least two positive terms. For one child $y$ the term is
$1/\rho_{T_y,y}(t)\ge d^*(t)$ by \eqref{eq:best}, so $d_i(t)>d^*(t)$. If $c_i$ has exactly one child $y$, then $T_y$ has $n-k$ vertices. It is not the star with
centre $y$, because then $G$ would be $H(n,k)$. So $\rho_{T_y,y}(t)<t+(n-k-1)/t$ by Lemma \ref{lem:tree}, and again $d_i(t)>d^*(t)$.
This proves \eqref{eq:strict}.

By Lemma \ref{lem:cycle}, \eqref{eq:H} and \eqref{eq:strict}, the quotient $M_G/M_F$ is for every $t>0$ greater than the corresponding
quotient for $H(n,k)$. The function $\arctan$ is increasing, so the integrand in \eqref{eq:uni} is for every $t>0$ smaller for $G$
than for $H(n,k)$. Hence $|D(G)|<|D(H(n,k))|$.

For fixed $t$ the number $d^*(t)$ is strictly decreasing in $n$. So the quotient \eqref{eq:H} is strictly decreasing in $n$, and
$|D(H(n,k))|$ is strictly increasing. For $G=C_k$ all $d_i$ are $0$ and the quotient is $M_{C_k}$, which is smaller than
\eqref{eq:H}. So $|D(H(n,k))|<|D(C_k)|$.

It remains to compute $D(C_k)$, which was done in \cite[Section 9]{AKMPZ}. The eigenvalues of $C_k$ are $2\cos(2\pi j/k)$ for integers $j$ with $|j|\le(k-1)/2$. They are positive exactly for
$|j|\le J$, where $J=\lfloor k/4\rfloor$. Since $4\cos^2\alpha=2+2\cos2\alpha$,
\[
\splus(C_k)=2(2J+1)+2\,\frac{\sin\bigl((2J+1)2\pi/k\bigr)}{\sin(2\pi/k)} .
\]
If $k=4J+3$, then $2(2J+1)=k-1$ and the quotient of the sines is $\sin(\pi/k)/\sin(2\pi/k)=\frac12\sec(\pi/k)$, so $\splus(C_k)=k-1+\sec(\pi/k)$. If $k=4J+1$, then
$2(2J+1)=k+1$ and the quotient is $-\frac12\sec(\pi/k)$, so $\splus(C_k)=k+1-\sec(\pi/k)$. In both cases \eqref{eq:half} gives $|D(C_k)|=2(\sec(\pi/k)-1)$.
\end{proof}

We note two consequences. For every unicyclic graph $G$ whose cycle has odd length $k$,
\begin{equation}\label{eq:AHL}
|D(G)|\le2\left(\sec\frac\pi k-1\right),
\end{equation}
by Theorem \ref{thm:length} if $G\ne C_k$, and with equality for $G=C_k$. This is the comparison of Akbari, Hu and Liu \cite{AHL}. The
right side decreases when $k$ grows.

As an example of the formulas, for $k=3$ equation \eqref{eq:H} reads
\[
t^3+3t+\frac{(t^2+1)\,t}{t^2+n-4}=\frac{t\,(t^4+nt^2+3n-11)}{t^2+n-4} ,
\]
in agreement with the matching numbers $1$, $n$ and $3n-11$ of $H(n,3)$.

\section{Proof of Theorem \ref{thm:min}}

We need two numerical facts.

\begin{lemma}\label{lem:num}
We have
\[
D(H(4,3))>1.4>0.3>2\left(\sec\frac\pi7-1\right)\qquad\text{and}\qquad
|D(H(6,5))|>0.24>0.13>2\left(\sec\frac\pi9-1\right).
\]
\end{lemma}

\begin{proof}
From $\cos x\ge1-x^2/2$ and $\pi<22/7$ we get $\cos(\pi/7)>0.899$ and $\cos(\pi/9)>0.939$. This gives
$2(\sec(\pi/7)-1)<0.23$ and $2(\sec(\pi/9)-1)<0.13$.

The characteristic polynomials of the two graphs follow from Lemma \ref{lem:sachs} or by direct calculation. The graph $H(4,3)$ is the triangle with a pendant vertex, with
\[
p(x)=x^4-4x^2-2x+1 .
\]
Since $p(2.17)<-0.001$ and $p(x)\to\infty$ for $x\to\infty$, the largest eigenvalue is greater than $2.17$. So $\splus(H(4,3))>2.17^2>4.7$, and
$D(H(4,3))=2\splus(H(4,3))-8>1.4$ by \eqref{eq:half}.

The graph $H(6,5)$ is the pentagon with a pendant vertex. It has the matching numbers $1$, $6$, $8$ and $1$, and one vertex remains if the pentagon is deleted. So its
characteristic polynomial is
\[
x^6-6x^4+8x^2-2x-1=(x-1)(x^2+x-1)(x^3-4x-1) .
\]
The positive roots are $1$, $(\sqrt5-1)/2$ and the only positive root $\alpha$ of $x^3-4x-1$. Since $2.12^3-4\cdot2.12-1>0.04$, we have
$\alpha<2.12$. Therefore
\[
\splus(H(6,5))<1+\frac{3-\sqrt5}2+2.12^2<1+0.382+4.495=5.877 ,
\]
and $D(H(6,5))=2\splus(H(6,5))-12<-0.24$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:min}]
Let $k$ be the length of the cycle of $G$. If $k$ is even, then $G$ is bipartite and $\splus(G)=\sminus(G)=n$. By Lemma \ref{lem:uni} and \eqref{eq:half} we have
$\sminus(H(n,3))<n$ for $n\ge4$ and $\splus(H(n,5))<n$ for $n\ge6$. So we may assume that $k$ is odd.

(a) Let $n\ge4$ and let $G$ be not isomorphic to $H(n,3)$.
\begin{itemize}
\item If $k\equiv1\pmod4$, then $D(G)<0$, so $\sminus(G)>n>\sminus(H(n,3))$.
\item If $k=3$, then $0<D(G)<D(H(n,3))$ by Lemma \ref{lem:uni} and Theorem \ref{thm:length}, so $\sminus(G)>\sminus(H(n,3))$ by \eqref{eq:half}.
\item If $k\equiv3\pmod4$ and $k\ge7$, then by \eqref{eq:AHL}, Lemma \ref{lem:num} and the monotonicity in Theorem \ref{thm:length}
\[
D(G)\le2\left(\sec\frac\pi k-1\right)\le2\left(\sec\frac\pi7-1\right)<D(H(4,3))\le D(H(n,3)),
\]
and again $\sminus(G)>\sminus(H(n,3))$.
\end{itemize}

(b) Let $n\ge6$ and let $G$ be not isomorphic to $H(n,5)$.
\begin{itemize}
\item If $k\equiv3\pmod4$, then $D(G)>0$, so $\splus(G)>n>\splus(H(n,5))$.
\item If $k=5$, then $|D(G)|<|D(H(n,5))|$ by Theorem \ref{thm:length}, and both differences are negative, so $\splus(G)>\splus(H(n,5))$.
\item If $k\equiv1\pmod4$ and $k\ge9$, then as before
\[
|D(G)|\le2\left(\sec\frac\pi k-1\right)\le2\left(\sec\frac\pi9-1\right)<|D(H(6,5))|\le|D(H(n,5))|,
\]
and again $\splus(G)>\splus(H(n,5))$.\qedhere
\end{itemize}
\end{proof}

\section{Proof of Theorem \ref{thm:sign}}

Consider the terms of \eqref{eq:sachs}. If $|V(S)|$ is even, the term is real. If $|V(S)|$ is odd, then $S$ contains an odd cycle
$C$. The other cycles of $S$ lie in $G-V(C)$, which is a forest, so $S=\{C\}$. Hence the imaginary part of $P(t)$ is
\[
\operatorname{Im}P(t)=-2\sum_C\operatorname{Im}\bigl(i^{-|V(C)|}\bigr)\,M_{G-V(C)}(t),
\]
where $C$ runs over the odd cycles of $G$. There is at least one of them. For $|V(C)|\equiv1\pmod4$ we have $i^{-|V(C)|}=-i$, and for $|V(C)|\equiv3\pmod4$
we have $i^{-|V(C)|}=i$. So $\operatorname{Im}P(t)$ is positive for all $t>0$ if $r=1$, and negative for all $t>0$ if $r=3$.

In particular $P(t)$ is never real. The continuous argument $\Theta(t)$ of $P(t)$ tends to $0$ for $t\to\infty$. For large $t$ it is therefore the
principal argument, which lies in $(0,\pi)$ if $r=1$ and in $(-\pi,0)$ if $r=3$. It cannot leave this interval, because at
its ends $P(t)$ would be real. So $\Theta(t)$ has the same sign for all $t>0$, positive for $r=1$ and negative for $r=3$, and
\eqref{eq:int} gives the theorem.\qed

\section{The programs}

The proofs above do not use a computer. The repository of this paper contains four small programs that check parts of them.
\begin{itemize}
\item \file{certificate.py} (Python, only fractions of integers) encloses all roots of the two characteristic polynomials in
Lemma \ref{lem:num} in short intervals with rational ends. It finds
$D(H(4,3))=1.612126\ldots$ and $D(H(6,5))=-0.290400\ldots$ and confirms that these numbers exceed the bounds $2(\sec(\pi/7)-1)$ and
$2(\sec(\pi/9)-1)$ in absolute value.
\item \file{test\_formula.cpp} compares \eqref{eq:uni}, evaluated by numerical integration, with the eigenvalues. It also checks the sign of $D(G)$ and the inequality \eqref{eq:AHL}. It takes $300$
unicyclic graphs for each of the cycle lengths $3,5,7,9,11$, the cycle itself and $299$ random graphs with at most $15$ vertices.
\item \file{test\_extremal.cpp} compares random unicyclic graphs with $H(n,k)$ as in Theorem \ref{thm:length}, for $k=3,5,7,9$ and
$k<n\le\min(k+9,17)$. In our run it tested $10704$ graphs. The largest quotient $|D(G)|/|D(H(n,k))|$ was about $0.9955$. It also prints the values from which
Table \ref{tab} was made.
\item \file{test\_sign.cpp} makes $400000$ random connected graphs with $4$ to $11$ vertices and tests Theorem \ref{thm:sign} on those that satisfy its
hypothesis. In our run these were $30212$ graphs with $r=1$ and $130672$ with $r=3$.
\end{itemize}
No test failed. The three test programs use floating point numbers and random graphs. They are evidence against mistakes and not part of the proof.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}